\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}

\numberwithin{equation}{section}

\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\title{Superexponentially decaying sequences in the Erd\H{o}s similarity problem}

\author{Generated by Vjekoslav Kova\v{c} using ChatGPT-6 Astra}

\address{Vjekoslav Kova\v{c}, University of Zagreb Faculty of Science, Department of Mathematics, Bijeni\v{c}ka cesta 30, 10000 Zagreb, Croatia}
\email{vjekovac@math.hr}

\date{October 9, 2026}

\begin{document}

\begin{abstract}
We prove a non-universality criterion for the Erd\H{o}s similarity conjecture that applies beyond exponential (i.e., geometric) decay. In particular, it covers decreasing positive null sequences satisfying $\log(1/a_n)=o(n\log\log n)$ and $\log(a_n/a_{n+1})\ge e^{-n^\alpha}$ eventually for some $0<\alpha<1$.
\end{abstract}

\maketitle

\section{The result}

An infinite set $A\subset\R$ is \emph{measure universal} if every
Lebesgue-measurable set of positive measure contains $x+sA$ for some
$x\in\R$ and $s\ne0$.  The Erd\H{o}s similarity conjecture
\cite{Erd74} asserts that no infinite set is measure universal.
We write $m(E)$ for Lebesgue measure and use natural logarithms.

Our main result concerns a countable union of finite configurations.

\begin{theorem}\label{thm:main}
Let
\[
 A=\bigcup_{j\ge1}\{c_j,c_j+b_{j,1},\ldots,c_j+b_{j,m_j}\}
\]
be bounded, where $m_j\in\N$, $c_j\in\R$, and
$b_{j,1}>\cdots>b_{j,m_j}>0$.
Suppose that numbers $\varepsilon_j\in(0,1]$ satisfy
\[
 \log\frac{b_{j,i}}{b_{j,i+1}}\ge\varepsilon_j
 \quad(1\le i<m_j).
\]
Put
\[
 \ell_j=\log\frac e{\varepsilon_j},\qquad
 B_j=\frac{m_j}{\ell_j},\qquad
 L_j=\log\frac{b_{j,1}}{b_{j,m_j}}.
\]
Assume, as $j\to\infty$, that
\begin{equation}\label{eq:main-hyp}
 B_j\longrightarrow\infty,
 \qquad L_j=o\bigl(m_j\log\log B_j\bigr).
\end{equation}
Then, for every $\eta\in(0,1)$, there is a compact $E\subset[0,1]$
with $m(E)>1-\eta$ containing no $x+sA$, $x\in\R$, $s\ne0$.
\end{theorem}

The logarithmic conditions are invariant under translation and positive rescaling
of each configuration.  The first limit is equivalent to
$\ell_j=o(m_j)$.  Reflection gives the analogous statement for
configurations on the other side of their anchors.

The first consequence gives an explicit condition allowing
superexponential decay.

\begin{corollary}\label{cor:global}
Let $a_1>a_2>\cdots>0$ tend to zero and suppose
\[
 \log\frac1{a_n}=o(n\log\log n).
\]
If, for some $\beta\in(0,1)$, eventually
\[
 d_n=\log\frac{a_n}{a_{n+1}}
 \ge\exp\left(-n\exp\bigl(- (\log n)^\beta\bigr)\right),
\]
then $\{a_n:n\ge1\}$ has the conclusion of Theorem~\ref{thm:main}.
In particular, it suffices that $d_n\ge e^{-n^\alpha}$ eventually
for some $\alpha\in(0,1)$.  No monotonicity of the $d_n$ is required.
\end{corollary}

The next consequence collects two conditions involving consecutive
ratios; the first is the result of Jiang and Xi \cite{JX26}.

\begin{corollary}\label{cor:ratios}
Let $a_n>0$.  Then $\{a_n:n\ge1\}$ has the conclusion of
Theorem~\ref{thm:main} under either of the following assumptions:
\begin{enumerate}
\item[(i)] $a_n\to0$ and $\liminf_{n\to\infty}a_{n+1}/a_n>0$;
\item[(ii)] $\displaystyle\limsup_{n\to\infty}\frac{a_{n+1}}{a_n}<1$
and $\displaystyle\log\frac{a_n}{a_{n+1}}=o(\log\log n)$.
\end{enumerate}
\end{corollary}

For example, Corollary~\ref{cor:ratios}(ii) covers
\begin{equation}\label{eq:examples}
 \begin{gathered}
 a_n =\exp\bigl(-n(\log\log n)^\theta\bigr),\qquad 0<\theta<1,\\
 a_n =\exp(-n\log\log\log n),\\
 a_n =\exp\left(-\frac{n\log\log n}{\log\log\log n}\right),
 \end{gathered}
\end{equation}
where the formulas are used for sufficiently large $n$.
All three examples decay superexponentially and have consecutive
ratios tending to zero.

Both corollaries are deduced in Section~\ref{sec:deductions}.

For background, see the surveys of Svetic \cite{Sve00} and Jung, Lai,
and Mooroogen \cite{JLM25}.
Falconer \cite{Fal84} and Eigen \cite{Eig85} treated sequences with
$a_{n+1}/a_n\to1$.  Humke and Laczkovich \cite{HL98} gave a finite
combinatorial characterization.  The probabilistic criteria of
Kolountzakis \cite{Kol97} and Chleb\'ik \cite[Theorem~15]{Chl15}
use finite subsets whose logarithmic normalized minimum-gap cost
is sublinear in their cardinality.

The classical relative-gap criterion does not cover
even a tail with ratios bounded above by a fixed $q<1$: the normalized
minimum gap of any $m$ selected points is at most
$q^{m-2}/(1-q)$.  The geometric-sequence draft \cite{OpenAI26} and
Jiang and Xi's extension \cite{JX26} to null sequences with
$\liminf_n a_{n+1}/a_n>0$ also exclude \eqref{eq:examples}.
To our knowledge, positive-measure affine avoidance for the examples
in \eqref{eq:examples} has not previously been established.

Bourgain \cite{Bou87} treated sums of three infinite sets;
Mora Cuellar, Iosevich, Kulkarni, Rojas Aravena, and Yavicoli
\cite{MIKRY26} treated two-fold sums and differences with a geometric
summand or a decreasing positive null summand whose adjacent ratios
are bounded away from zero.
Such sumset results do not imply nonuniversality of the summands.

Recent progress for uncountable sets includes results for thin
Cantor sets \cite{Kol23,IY26}, sets of positive logarithmic dimension
above suitable thresholds \cite{SY26}, and sets supporting Rajchman
measures \cite{IKMRY26}.  These do not imply the corresponding
assertion for a contained countable sequence.

Related variants concern bi-Lipschitz embeddings \cite{FLX24},
unbounded sequences and sets of large measure in every unit interval
\cite{KP25,GMY25}, and dilations bounded away from zero \cite{Ber26}.
Their conclusions differ from positive-measure avoidance of every
nontrivial affine copy.

Our proof modifies the finite-tree construction of \cite{OpenAI26}.
Either a short block admits the classical random-grid construction,
or every such block decreases enough to stabilize the tree.
We then average over shifted index windows and a random stopping
vertex and add the missed anchors to the hitting set.

\section{Finite configurations and periodic hitting sets}

An affine change of $A$ does not change the family of its
nontrivial affine copies.
We may therefore assume throughout the proof that
$\operatorname{diam}A\le1/8$.
All positive offsets of configurations in $A$ are then
at most $1/8$.

For every $p\in(0,1)$, we will find a measurable $1$-periodic $H$ with
$m(H\cap[0,1))<2p$ that meets every $x+tA$, $x\in\R$, $t\in[1,2]$.
We call copies with $t\in[1,2]$ \emph{normalized copies}.
It suffices to hit every normalized copy of one finite configuration
in $A$.  Translating that configuration to its anchor does
not affect this assertion, since the translation parameter $x$ is
arbitrary.

The following elementary construction will handle short blocks.

\begin{lemma}\label{lem:direct}
Let $Y_j\subset A$ be finite sets with $r_j+1$ points,
diameter $R_j$, and minimum distance $s_j$ between distinct points.
If $r_j\to\infty$ and
\[
 \log(R_j/s_j)=o(r_j),
\]
then for every $p\in(0,1)$ there is a measurable $1$-periodic $H$
with $m(H\cap[0,1))<2p$ meeting every $x+tA$,
$x\in\R$, $t\in[1,2]$.
\end{lemma}

\begin{proof}
Fix $p$ and one configuration, omitting its subscript.  Subtract its
minimum to obtain $0=u_0<u_1<\cdots<u_r=R$.
Set $q=2^{\lceil\log_2(4/s)\rceil}$, so $4/s\le q<8/s$.
Independently color the $q$ cells of the grid $q^{-1}\mathbb Z$
in $[0,1)$ with probability $p$, extend the coloring $1$-periodically,
and let $B$ be the union of the colored half-open cells.
Then $\EE m(B\cap[0,1))=p$.

For fixed $x$ and $t\in[1,2]$, the $r$ positive test points
$x+tu_i$ occupy distinct cells: their mutual distances are at least
$s$, and they lie in an interval of length at most $2R\le1/4$.
Their failure probability is $(1-p)^r\le e^{-pr}$.
As $t$ varies, the whole vector of cell addresses changes only when
one test crosses a grid boundary.  Including the endpoints, at most
\[
 2+r+q\sum_{i=1}^r u_i\le12rR/s
\]
representatives suffice.  The cells include their left endpoints,
so the cell-address vectors are right-continuous in $t$.

Define the open periodic set
\[
 Z=\{x:\exists t\in[1,2],\ x+tu_i\notin\overline B
                    \text{ for all }1\le i\le r\}.
\]
Taking the closure of $B$ adds only finitely many endpoints per
period.  A union bound and integration give
\[
 \EE m(Z\cap[0,1))\le12r(R/s)e^{-pr}\longrightarrow0.
\]
Some realization therefore has
$m(\overline B\cap[0,1))+m(Z\cap[0,1))<2p$.  The set
$H=\overline B\cup Z$ hits every $x+t\{0,u_1,\ldots,u_r\}$:
if the positive tests all miss $\overline B$, their anchor $x$
belongs to $Z$.  It consequently hits every normalized copy of
$A$.
\end{proof}

\section{The short-block dichotomy}
\label{sec:dichotomy}

We now prove Theorem~\ref{thm:main}.  Fix $p\in(0,1)$ and let the
family index tend to infinity.
Suppress the family index and write
\[
 b_1>\cdots>b_m>0,\qquad
 \ell=\log(e/\varepsilon),\quad K =m/\ell,\quad
 L=\log(b_1/b_m).
\]
Choose the integers
\[
 M=\left\lfloor\frac{\log\log K}{2\log4}\right\rfloor,
 \qquad D=4^M,\qquad q=(4M)^D,\qquad
 g=\left\lfloor\frac{m}{2q}\right\rfloor,\qquad N=gq.
\]
We use only sufficiently large configurations, so $M,g\ge2$.
Since $K\to\infty$,
\[
 M\asymp\log\log K,\quad
 \log q=O\bigl(\sqrt{\log K}\log\log\log K\bigr)
       =o(\log K),\quad
 N\sim m/2.
\]
In particular,
\begin{equation}\label{eq:small-costs}
 \ell+\log m=o(g),\qquad \frac{L}{MN}\longrightarrow0.
\end{equation}
Indeed, $q=K^{o(1)}$ and $m=\ell K$ give
$\ell/g\sim2q/K\to0$ and $g=m^{1-o(1)}$.
The last limit follows from \eqref{eq:main-hyp}.

Put
\begin{equation}\label{eq:threshold}
 T=4(\ell+\log q)=o(g).
\end{equation}
Suppose first that, for infinitely many configurations, some block
$b_v,\ldots,b_{v+g}$ has logarithmic span at most $T$.
Its diameter is at most $b_v$, and its minimum ordinary gap is at least
$(1-e^{-\varepsilon})b_{v+g}\ge(\varepsilon/2)b_{v+g}$.
The logarithm of its diameter divided by its minimum gap is at most
\[
 \log\frac{b_v}{(\varepsilon/2)b_{v+g}}
 \le T+\ell+\log2=o(g).
\]
These are finite subsets of the original configurations in
$A$, after putting back their anchors.
Lemma~\ref{lem:direct} gives the required periodic hitting sets.

We may henceforth pass to a subfamily for which no such block exists.
Thus
\begin{equation}\label{eq:block-drop}
 \log\frac{b_v}{b_{v+g}}>T
 \qquad(1\le v\le m-g).
\end{equation}
This block decrease will stabilize the tree.

\section{Windows, averaging, and grids}

Take the complete ordered $M$-ary tree of depth $D$, with leaves of
height $0$, and set $\ell_h=g(4M)^h$ for $0\le h\le D$.
Assign its root the integer interval $[1,N]$, where $N=\ell_D$.
A height-$h$ vertex has an interval of length $\ell_h$.
Divide this into $M$ consecutive blocks of length $4w$, where
$w=\ell_{h-1}$.  In each block, use the first $2w$ indices as
the window of the edge to that child, leave the next $w$ unused,
and assign the final $w$ indices to the child:
\[
 4w=\underbrace{2w}_{\text{edge window}}
       +\underbrace{w}_{\text{gap}}
       +\underbrace{w}_{\text{child interval}}.
\]
Leaf intervals are unused.  Every vertex interval ends with $g$
unused indices.  Consequently consecutive windows have at least
$g$ unused indices between them.  Their order is preorder: an edge
precedes its child's whole subtree, which precedes the next sibling
edge.

Write $W_e=[u_e,v_e]\cap\N$, $\mathcal I=\bigcup_eW_e$, and
$r_e=|W_e|$.  If $v_e^*$ is the largest endpoint among the window
and its descendant windows, the construction gives
\[
 r_e=2\ell_{h-1},\qquad v_e^*-u_e+1\le2r_e
\]
for an edge from a height-$h$ vertex.

Choose $J$ uniformly from $\{0,\ldots,N-1\}$ and shift all indices
by $J$.  Since $2N\le m$, every selected index belongs to the
finite configuration.  Set
\[
 A_e(J)=\log\frac{b_{J+u_e}}{b_{J+v_e^*}}.
\]
In the average over $J$, each consecutive logarithmic gap appears
at most $2r_e$ times.  Their total sum is $L$, so
\[
 \EE_J A_e(J)\le\frac{2r_e L}{N}.
\]
Call an edge good if $A_e(J)\le pMr_e/8$, and an internal vertex
good if at least $M/2$ of its outgoing edges are good.
At a fixed vertex, its outgoing windows have a common length $r$.
If it is bad, the sum of its outgoing $A_e(J)$ exceeds $pM^2r/16$.
Markov's inequality therefore gives
\begin{equation}\label{eq:badvertex}
 \PP_J(U\text{ is bad})\le\frac{32L}{pMN}.
\end{equation}

Set
\[
 c_\varepsilon=\frac8\varepsilon,
 \qquad \log c_\varepsilon\le\ell+\log8.
\]
Conditional on $J=j$, abbreviate $a_n=b_{j+n}$ and use the grids
\[
 \Gamma_k=n_k^{-1}\mathbb Z,\qquad
 n_k=2^{\lceil\log_2(c_\varepsilon/a_k)\rceil},\qquad
 c_\varepsilon/a_k\le n_k<2c_\varepsilon/a_k.
\]
Cells include their left endpoints and exclude their right endpoints.
The grids are nested because the $n_k$ are nondecreasing powers of two.

Call $x$ stable for $j$ if, for every window except the first, with
$v'$ the endpoint of its predecessor,
\[
 (x,x+2a_{u_e}]\cap\Gamma_{v'}=\varnothing.
\]
For a fixed window, the bad centers in $[0,1)$ have measure at most
\[
 2n_{v'}a_{u_e}\le4c_\varepsilon\frac{a_{u_e}}{a_{v'}}
 \le4c_\varepsilon e^{-T}.
\]
The last inequality follows from \eqref{eq:block-drop}, since
$u_e-v'\ge g+1$.  There are at most $2M^D$ windows.  The stable
set $S_j$ thus satisfies, uniformly in $j$,
\[
 m((\R\setminus S_j)\cap[0,1))\le8c_\varepsilon M^D e^{-T}
 \longrightarrow0.
\]
Indeed, $D\log M\le\log q$ and \eqref{eq:threshold} give
$\log(8c_\varepsilon M^D e^{-T})\le O(1)-3\ell-3\log q\to-\infty$.
At a stable center, translation by $ta_n$, $n\in W_e$,
$t\in[1,2]$, preserves the cell of every grid attached to an edge
preceding $e$.  It preserves the cell of $\Gamma_{v'}$ because
$ta_n\le2a_{u_e}$, and hence all earlier cells by nesting.

At every center, the points $x$ and $x+ta_n$, $n\in W_e$, occupy
distinct cells of $\Gamma_{v_e}$ and all finer grids.
Their mutual distances are at least
$(1-e^{-\varepsilon})a_{v_e}$, whereas the cell width is at most
$a_{v_e}/c_\varepsilon$.  They lie in an interval of length at most
$2a_1\le1/4$, so their circular distances equal their ordinary
distances.

\section{A random stopping tree}

All cell values below are chosen on $[0,1)$ and extended $1$-periodically.
After choosing $J=j$, give each edge $e$ an independent random
$1$-periodic selector $S_e$, constant on the cells of $\Gamma_{v_e}$,
with independent fair cell values.  Give each nonroot vertex $V$
an independent color function $T_V$ on its incoming grid, with
independent Bernoulli-$p$ cell values.  At the root use a single
Bernoulli-$p$ constant.  Conditional on $J$, all cell values chosen
within one period and the root color are mutually independent;
the joint probability space is finite.

Starting at the root, route a point $z$ to the first child whose
incoming selector equals $1$ at $z$.  Stop if all $M$ selectors
vanish or if a leaf is reached.  If $V(z)$ is the stopping vertex,
define
\[
 B=\{z:T_{V(z)}(z)=1\}.
\]
Every realization is a finite union of half-open cells per period.
Conditioning on $J$ and all selectors fixes the color address read
at $z$; the color value at that address still has conditional mean $p$.
Hence
\begin{equation}\label{eq:mean}
 \EE m(B\cap[0,1))=p.
\end{equation}

For each fixed $x,j$, the center values $S_e(x)$ are independent
fair bits.  Thus the law of $V(x)$ is independent of both $x$ and $j$.
The probability of reaching a leaf without an internal stop is
\[
 (1-2^{-M})^D\le e^{-2^M}.
\]
Write $w_U$ for the stopping probability at an internal vertex $U$.
Since $\sum_Uw_U\le1$ and the weights do not depend on $J$,
\eqref{eq:badvertex} gives
\[
 \PP(V(x)\text{ is internal and bad for }J)
 =\sum_Uw_U\PP_J(U\text{ is bad})
 \le\frac{32L}{pMN}.
\]
This averaging is performed before imposing stability.

Fix $J=j$ and $x\in S_j$, and reveal $S_e(x)$ for every edge.
Condition on an assignment $\xi$ for which the stopping vertex $U$
is internal and good.  Its outgoing window length $r$ and the set
$G\subset\{1,\ldots,M\}$ of indices of its good outgoing edges
are now fixed, with $|G|\ge M/2$.
Write $e_i=(U,i)$ for the edge to child $U_i$.
All outgoing selectors vanish
at the center.  Other selector entries retain their independent
laws because their addresses were fixed before this conditioning.

Let $V_i(z)$ be the stopping vertex reached by starting at child
$U_i$, and set 
\[
 Q_i(z)=S_{e_i}(z)T_{V_i(z)}(z)
\]
for $i\in G$.
For $n\in W_{e_i}$, stability preserves the center's decisions at
ancestors of $U$ and its zero selectors at children $1,\ldots,i-1$.
All those edges precede $e_i$, whether or not they are good.  Thus
\begin{equation}\label{eq:localhit}
 Q_i(x+ta_n)=1\quad\Longrightarrow\quad x+ta_n\in B.
\end{equation}

For fixed $t$, the $|G|r$ test selectors are independent fair bits
under this conditioning.  Within each table they occupy distinct
cells and avoid its exposed center cell; different edges have
independent tables.  Now condition on all selectors.  The tests read
colors at distinct vertex--cell pairs.  Different child subtrees are
disjoint; within one subtree, tests stopping at the same vertex
remain separated because its grid refines the incoming grid of that
subtree.  The colors read are independent Bernoulli-$p$ variables.
If $k$ selectors succeed, the failure probability is $(1-p)^k$.
Averaging over the selectors gives
\begin{equation}\label{eq:product}
 \PP\bigl(Q_i(x+ta_n)=0\text{ for all }i\in G,\ n\in W_{e_i}
              \mid J=j,\xi\bigr)
 =(1-p/2)^{|G|r}\le e^{-pMr/4}.
\end{equation}

Each $Q_i$ is constant on the cells of $\Gamma_{v_{e_i}^*}$,
since it uses only its edge and child subtree.  Goodness bounds the
number of crossings of that grid by a single test path by
\[
 1+a_n n_{v_{e_i}^*}
 \le1+2c_\varepsilon e^{A_{e_i}(j)}
 \le1+2c_\varepsilon e^{pMr/8}.
\]
Collect the crossing times and the endpoints $1,2$.  At most
$C_\varepsilon Mr e^{pMr/8}$ representatives are needed, where
$C_\varepsilon=4(1+c_\varepsilon)$.
They depend only on the geometry and the exposed assignment, not
on the unexposed random entries.  Right-continuity of the cell-address
vectors ensures that these representatives cover every scale.
Equations~\eqref{eq:localhit}--\eqref{eq:product} and a union bound give
\[
 \PP\bigl(\exists t\in[1,2]\ \forall n\in\mathcal I:
         x+ta_n\notin B\mid J=j,\xi\bigr)
 \le C_\varepsilon Mr e^{-pMr/8}
 \le2C_\varepsilon Mg e^{-pMg/4}\longrightarrow0.
\]
Here $r\ge2g$, and $r\mapsto r e^{-pMr/8}$ is decreasing on this
range for large configurations.  Moreover
$\log(C_\varepsilon Mg)=O(\ell+\log m+\log M)=o(g)$ by
\eqref{eq:small-costs}.  The estimate is uniform over the good
stopping vertices.

\section{Repair and all dilations}

For each joint outcome, let
\[
 Z=\{x:\exists t\in[1,2]\ \forall n\in\mathcal I,
                     \ x+tb_{J+n}\notin\overline B\}.
\]
The set $Z$ is open and periodic: it is a union, over $t$, of finite
intersections of open translates of $\R\setminus\overline B$.
Taking the closure of $B$ adds finitely many endpoints per period,
so $m(\overline B\cap[0,1))=m(B\cap[0,1))$.

A missed center is unstable, reaches a leaf without stopping,
stops at a bad vertex, or fails all its good-vertex tests at some
scale.  Integrating the preceding bounds yields
\[
 \EE m(Z\cap[0,1))\le8c_\varepsilon M^D e^{-T}+e^{-2^M}
       +\frac{32L}{pMN}+2C_\varepsilon Mg e^{-pMg/4}
 \longrightarrow0.
\]
Stability is integrated separately, so no independence of $J$
and $x\in S_J$ is assumed.
Together with \eqref{eq:mean}, this gives a realization with
$m(\overline B\cap[0,1))+m(Z\cap[0,1))<2p$.  Set $H=\overline B\cup Z$.
If a normalized copy of $\{0,b_1,\ldots,b_m\}$ misses the closed
colored part at every selected positive offset, its anchor lies
in $Z$.  Thus $H$ hits every such copy.  Restoring the anchor $c$
shows that it hits every normalized copy of $A$.

The dense-block case in Section~\ref{sec:dichotomy} gives the same
conclusion by Lemma~\ref{lem:direct}.  Thus, for every $p\in(0,1)$, a
periodic hitting set $H$ with $m(H\cap[0,1))<2p$ has been constructed.

Choose $p_k>0$, $k\in\mathbb Z$, with
$4\sum_kp_k\max(1,2^k)<\eta$ and obtain corresponding sets $H_k$.
Put
\[
 C=\bigcup_{k\in\mathbb Z}\bigl(2^kH_k\cup(-2^kH_k)\bigr).
\]
Periodicity gives
\[
 m(C\cap[0,1])\le4\sum_kp_k\max(1,2^k)<\eta.
\]
For positive $s$, write $s=2^kt$ with $t\in[1,2)$ and apply the
normalized hitting property at $2^{-k}x$.  Negative dilations are
handled by reflection.  Hence $C$ meets every nontrivial affine
copy of $A$.
By inner regularity choose a compact $E\subset[0,1]\setminus C$
with $m(E)>1-\eta$.  This set contains no nontrivial affine copy
of $A$, proving Theorem~\ref{thm:main}.

\section{Deductions from the main theorem}
\label{sec:deductions}

We use the elementary observation that a compact set avoiding every
nontrivial affine copy of $Y\subset\overline X$ also avoids every
nontrivial affine copy of $X$: closedness would otherwise force it
to contain the corresponding copy of $\overline X$ and hence of $Y$.

\begin{proof}[Proof of Corollary~\ref{cor:global}]
The function $n\exp(- (\log n)^\beta)$ is eventually increasing.
For all large $n$, the first $n$ points have every logarithmic gap
at least
\[
 \varepsilon_n=\exp\left(-n\exp\bigl(- (\log n)^\beta\bigr)\right);
\]
the finitely many initial positive gaps also exceed this quantity
eventually.  Thus
\[
 \ell_n=1+n\exp\bigl(- (\log n)^\beta\bigr),\qquad
 \frac n{\ell_n}\sim e^{(\log n)^\beta},\qquad
 \log\log(n/\ell_n)\sim\beta\log\log n.
\]
Their logarithmic span is $\log(a_1/a_n)=o(n\log\log n)$.
Apply Theorem~\ref{thm:main}, using all sufficiently large $j$, with
$c_j=0$, $m_j=j$, and $b_{j,i}=a_i$ for $1\le i\le j$.
The resulting countable set is
$\{0\}\cup\{a_n:n\ge1\}$, so the observation above gives the
conclusion for $\{a_n:n\ge1\}$.
The special case follows because, for any fixed $\alpha,\beta\in(0,1)$,
$n^\alpha\le n\exp(- (\log n)^\beta)$ eventually.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratios}]
In case~(i), choose $c\in(0,1)$ with $a_{n+1}\ge ca_n$ eventually.
Starting sufficiently far out, select the first subsequent term
at most $e^{-1}$ times the preceding selected term.  If the selected
terms are $b_j$, first passage gives
\[
 ce^{-1}b_j<b_{j+1}\le e^{-1}b_j.
\]
Their logarithmic gaps lie between $1$ and $1+\log(1/c)$.
The first $m$ selected points therefore have $\varepsilon=1$,
$\ell=1$, and $L=O(m)$.  Apply Theorem~\ref{thm:main} to
$\{0\}\cup\{b_j:j\ge1\}$ and use the observation above.

In case~(ii), the sequence is eventually strictly decreasing to zero,
and $d_n=\log(a_n/a_{n+1})$ is eventually bounded below by a positive
constant.  Telescoping gives
\[
 \log\frac1{a_n}
 =\log\frac1{a_1}+\sum_{k=1}^{n-1}d_k
 =o(n\log\log n).
\]
Apply Corollary~\ref{cor:global} to a tail.
Avoiding that tail also avoids the whole sequence.
\end{proof}

For the examples in \eqref{eq:examples}, write $a_n=e^{-nf(n)}$.
In each case, $f(n)\to\infty$, $f(n)=o(\log\log n)$, and
$xf'(x)=o(f(x))$.  The mean value theorem gives
$\log(a_n/a_{n+1})\sim f(n)$, verifying
Corollary~\ref{cor:ratios}(ii).

The finite-pattern formulation also includes the classical
translation-invariant criterion of \cite{Chl15}.
Let $X$ be bounded, and let $Y_j\subset\overline X$ have $m_j+1$
points, diameter $R_j$, and minimum distance $s_j$ between distinct points.
Suppose that $m_j\to\infty$ and $H_j=\log(R_j/s_j)=o(m_j)$.
Anchor each $Y_j$ at its minimum.
The positive offsets have logarithmic span at most $H_j$ and
consecutive logarithmic gaps at least $s_j/R_j$:
indeed, $\log(u/v)\ge(u-v)/u$ for $u>v>0$.
Taking $\varepsilon_j=s_j/R_j$ gives
$\ell_j=1+H_j=o(m_j)$ and verifies \eqref{eq:main-hyp}.
Apply Theorem~\ref{thm:main} to $\bigcup_jY_j$ and use the same
observation to obtain the conclusion for $X$.

\section*{AI disclosure}
The manuscript was generated by OpenAI's ChatGPT-6 Astra on October 9, 2026, in
\href{https://chatgpt.com/share/6ac9573e-2d70-83ed-95af-151df1578f46}{this chat}, 
guided by a sequence of (somewhat generic) prompts.
My intention is to digest and address the proof in a cooperative, non-competitive, time-insensitive environment.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3pt}
\bibitem{Ber26}
A.~B\"erd\"ellima,
\emph{Almost Erd\H{o}s sets},
Proc. Edinb. Math. Soc. \textbf{69} (2026), no.~3, 932--940.
\href{https://doi.org/10.1017/S0013091526101370}{doi:10.1017/S0013091526101370}.

\bibitem{Bou87}
J.~Bourgain,
\emph{Construction of sets of positive measure not containing an affine
image of a given infinite structure},
Israel J. Math. \textbf{60} (1987), no.~3, 333--344.
\href{https://doi.org/10.1007/BF02780397}{doi:10.1007/BF02780397}.

\bibitem{Chl15}
M.~Chleb\'ik,
\emph{On the Erd\H{o}s similarity problem},
preprint (2015),
\href{https://arxiv.org/abs/1512.05607}{arXiv:1512.05607}.

\bibitem{Eig85}
S.~J.~Eigen,
\emph{Putting convergent sequences into measurable sets},
Studia Sci. Math. Hungar. \textbf{20} (1985), nos.~1--4, 411--412.

\bibitem{Erd74}
P.~Erd\H{o}s,
\emph{Problems},
Math. Balkanica \textbf{4} (1974), 203--204, Problem~4.33.7*.

\bibitem{Fal84}
K.~J.~Falconer,
\emph{On a problem of Erd\H{o}s on sequences and measurable sets},
Proc. Amer. Math. Soc. \textbf{90} (1984), no.~1, 77--78.
\href{https://doi.org/10.2307/2044671}{doi:10.2307/2044671}.

\bibitem{FLX24}
D.-J.~Feng, C.-K.~Lai, and Y.~Xiong,
\emph{Erd\H{o}s similarity problem via bi-Lipschitz embedding},
Int. Math. Res. Not. IMRN \textbf{2024}, no.~17, 12327--12342.
\href{https://doi.org/10.1093/imrn/rnae167}{doi:10.1093/imrn/rnae167}.

\bibitem{GMY25}
X.~Gao, Y.~Mooroogen, and C.~H.~Yip,
\emph{On an Erd\H{o}s similarity problem in the large},
Bull. London Math. Soc. \textbf{57} (2025), no.~6, 1801--1818.
\href{https://doi.org/10.1112/blms.70062}{doi:10.1112/blms.70062}.

\bibitem{HL98}
P.~D.~Humke and M.~Laczkovich,
\emph{A visit to the Erd\H{o}s problem},
Proc. Amer. Math. Soc. \textbf{126} (1998), no.~3, 819--822.
\href{https://doi.org/10.1090/S0002-9939-98-04167-7}
{doi:10.1090/S0002-9939-98-04167-7}.

\bibitem{IKMRY26}
A.~Iosevich, N.~Kulkarni, N.~Mora Cu\'ellar, I.~Rojas Aravena,
and A.~Yavicoli,
\emph{The Erd\H{o}s similarity conjecture and Rajchman measures},
preprint (2026),
\href{https://arxiv.org/abs/2609.04456}{arXiv:2609.04456}.

\bibitem{IY26}
A.~Iosevich and A.~Yavicoli,
\emph{Falconer lattice sets and the Erd\H{o}s similarity problem},
preprint (2026),
\href{https://arxiv.org/abs/2604.01493}{arXiv:2604.01493}.

\bibitem{JX26}
K.~Jiang and L.~Xi,
\emph{The Erd\H{o}s similarity problem for null sequences with adjacent
ratios bounded below},
preprint, October 8, 2026,
\href{https://arxiv.org/abs/2610.11449}{arXiv:2610.11449v1}.

\bibitem{JLM25}
Y.~Jung, C.-K.~Lai, and Y.~Mooroogen,
\emph{Fifty years of the Erd\H{o}s similarity conjecture},
Res. Math. Sci. \textbf{12} (2025), Article~9.
\href{https://doi.org/10.1007/s40687-025-00495-w}{doi:10.1007/s40687-025-00495-w}.
Correction: \emph{ibid.} \textbf{12} (2025), Article~50,
\href{https://doi.org/10.1007/s40687-025-00537-3}{doi:10.1007/s40687-025-00537-3}.

\bibitem{Kol97}
M.~N.~Kolountzakis,
\emph{Infinite patterns that can be avoided by measure},
Bull. London Math. Soc. \textbf{29} (1997), no.~4, 415--424.
\href{https://doi.org/10.1112/S0024609397003056}
{doi:10.1112/S0024609397003056}.

\bibitem{Kol23}
M.~N.~Kolountzakis,
\emph{Sets of full measure avoiding Cantor sets},
Bull. Hellenic Math. Soc. \textbf{67} (2023), 1--11.
\href{https://arxiv.org/abs/2209.10823}{arXiv:2209.10823}.

\bibitem{KP25}
M.~N.~Kolountzakis and E.~Papageorgiou,
\emph{Large sets containing no copies of a given infinite sequence},
Anal. PDE \textbf{18} (2025), no.~1, 93--108.
\href{https://doi.org/10.2140/apde.2025.18.93}{doi:10.2140/apde.2025.18.93}.

\bibitem{MIKRY26}
N.~Mora Cuellar, A.~Iosevich, N.~Kulkarni, I.~Rojas Aravena,
and A.~Yavicoli,
\emph{The Erd\H{o}s similarity conjecture for two-fold sumsets with a
geometric summand},
preprint (2026),
\href{https://arxiv.org/abs/2607.03584v2}{arXiv:2607.03584v2}.

\bibitem{OpenAI26}
OpenAI,
\emph{The geometric case of the Erd\H{o}s similarity conjecture},
research draft, October 5, 2026.
\href{https://github.com/openai/math/blob/main/preprints/The-geometric-case-of-the-Erdos-similarity-conjecture-October-5-2026/geometric-erdos-similarity.pdf}{Source draft}.

\bibitem{SY26}
P.~Shmerkin and A.~Yavicoli,
\emph{Full measure universality for Cantor sets},
Adv. Math. \textbf{495} (2026), Article~110978.
\href{https://doi.org/10.1016/j.aim.2026.110978}{doi:10.1016/j.aim.2026.110978}.
\href{https://arxiv.org/abs/2503.21079}{arXiv:2503.21079}.

\bibitem{Sve00}
R.~E.~Svetic,
\emph{The Erd\H{o}s similarity problem: a survey},
Real Anal. Exchange \textbf{26} (2000/01), no.~2, 525--539.
\end{thebibliography}
\end{document}